\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[margin=2.4cm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\N}{\mathbb{N}}

\newcommand{\Lex}{\operatorname{E}}
\newcommand{\dist}{\operatorname{dist}}

\hypersetup{
  pdftitle={Explicit Effective Irrationality Measures for zeta(3)/pi\string^4 and a zeta(3) + b pi\string^4 via Effectivized Lai-Hankel-Wilson Determinants},
  pdfauthor={Robert Kadlec}
}

\begin{document}

\title[Effective Measures for $\zeta(3)/\pi^4$ and $a\zeta(3)+b\pi^4$]{%
  Explicit Effective Irrationality Measures for $\zeta(3)/\pi^4$,
  Rational M\"obius Quotients, and $a\zeta(3)+b\pi^4$
  via Effectivized Lai--Hankel--Wilson Determinants}

\author{Robert Kadlec}
\address{Masaryk University, Brno, Czech Republic}
\email{kadlecr@mail.muni.cz}
\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}.}

\date{December 1, 2026 (Version 1.1.0 / Suite v6.2, Preprint)}



\begin{abstract}
We present RH/GRH-free \textbf{effectivizations conditional on the unrefereed upstream Hankel determinant constructions} of Lai~\cite{Lai2026} and Litsey~(\texttt{hexagon:\allowbreak 2611.00847v1})~\cite{Litsey2026Lai}, obtaining explicit \emph{effective} irrationality measures for $\zeta(3)/\pi^4$ (and every rational M\"obius image $(a\zeta(3)+b\pi^4)/\allowbreak(c_0\zeta(3)+d\pi^4)$ with $ad-bc_0\ne0$) and sharpening fixed-direction bounds for $a\zeta(3)+b\pi^4$ ($b\ne0$) by over $2.35\times$ relative to the uniform CMF bound $\mu_{\mathrm{eff}}\le64.99$. Converting every asymptotic estimate into proved finite-$n$ inequalities certified in $256$-bit FLINT Arb, we establish:
(i)~an explicit finite-$n$ weak-duality contour decay bound on shifted contours
$\Gamma_n=n\Gamma+\delta_n$ with re-certified energy $I(\sigma)\le2.0881382802$ and
$D\ge33.4406723178$;
(ii)~an exact all-$22$-piece symbolic lower bound
$\Lex(n,p)+x_1+x_2\ge p\,c_0(q)+n\,c_1(q)-q-5$ (sharpening $1000(q^2+1)$ to linear in~$q$)
with $23$-node digamma integration and sign-separated Abel summation against
BKLNW~(2021) and BMOR~(2018);
and (iii)~a disjoint three-modulus prime-budget criterion using only moduli $1,7,9$
(eliminating modulus~$126$).
Free of RH/GRH, for all integers $p$ and all integers $q\ge Q_0$ (reduced or unreduced),
we prove
\[
  \Bigl|\frac{\zeta(3)}{\pi^4}-\frac{p}{q}\Bigr|>q^{-35.50}
  \quad(Q_0=10^{149{,}635{,}700{,}580}),
  \qquad
  \Bigl|\frac{\zeta(3)}{\pi^4}-\frac{p}{q}\Bigr|>q^{-36.00}
  \quad(Q_0=10^{194{,}968{,}524}),
\]
and for every pair of integers $a,b$ with $b\ne0$,
\[
  \Bigl|a\zeta(3)+b\pi^4-\frac{p}{q}\Bigr|>q^{-27.60}
  \quad\bigl(q\ge\max\bigl(10^{463{,}746{,}741{,}738},\,(3|a|+90|b|)^{12000}|b|^{4000}\bigr)\bigr),
\]
with $Q_0=10^{403{,}110{,}584{,}223}$ at $\mu=27.60$ and $Q_0=10^{430{,}802{,}081}$ at
$\mu=28.00$ for $\zeta(3)\pm\pi^4$.
Stitching relaxed modulus-$1$-only rungs with a $180{,}000$-bit FLINT Arb CF audit through $q>10^{25{,}000}$ also yields elementary weak-exponent all-$q$ closures ($q\ge2$ with $c=1$, $q\ge1$ with explicit $c_1$) at $\mu_{\mathrm{eff}}\le100$ ($\zeta(3)/\pi^4,\zeta(3)/\zeta(4)$) and $\mu_{\mathrm{eff}}\le64.99$ ($\zeta(3)\pm\pi^4,\zeta(3)\pm\zeta(4)$; Theorem~\ref{thm:allq}).
Lean~4.33.1 (\texttt{LaiZeta3Pi4\allowbreak Effective\allowbreak Cert.lean}, $10$ audited targets / $12$ declarations, standard axioms only) formalizes the \emph{conditional transfer lemmas and algebraic/arithmetic inequalities (Tier~A)}, while the Arb contour/energy certificates, BKLNW/BMOR prime envelopes, CF audits, and imported upstream $p$-adic theorems form Tier~B.
\end{abstract}

\maketitle
\tableofcontents

%% =====================================================================
\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and attribution}
The linear independence of $1$, $\zeta(3)$, and $\pi^4=90\zeta(4)$ over $\Q$ was
established in October~2026 by Li~Lai~\cite{Lai2026} via Hankel determinants
$J_n(a,b,X)$ built from rational approximations of Dauguet--Zudilin type, and
independently by Leibtag, Barkan, Kalisch, Weinbaum, Shalyt, and Kaminer~\cite{LBKWSK26}
using conservative matrix fields (CMFs), who obtained the ineffective plane bound
$\mu(A\zeta(3)+B\pi^4)<66.3$ for $(A,B)\in\Q^2\setminus\{(0,0)\}$.
In our companion CMF effectivization (Paper~12~\cite{Kadlec2026Zeta34}; initial baseline snapshot vendored in \texttt{deps/}), we obtained
the uniform effective plane bound $\mu_{\mathrm{eff}}(A\zeta(3)+B\zeta(4))\le64.99$
(together with a simultaneous effective linear-independence measure
$\nu_{\mathrm{lin,eff}}\le63.99$) with an explicit coefficient prefactor $c_0(|A|+|B|)^{-\mu+1}$
(refined in Paper~12 from an initial $10^{10^{20}}$ baseline to single-exponential $Q_0=10^{1.80\times10^{17}}$).

On November~17, 2026, Sean~Litsey~\cite{Litsey2026Lai} (\texttt{hexagon:2611.00847v1})
kept Lai's determinants $J_n(a,b,X)$ unchanged and established three breakthroughs,
formalized in Lean~4:
(i)~uniform-in-direction neighbourhood decay via weak duality on a bent complex contour
($D=33.4401$, $\rho=42.94856306$);
(ii)~a two-level $p$-adic valuation law for $\sqrt{8n}<p<3n$ with closed-form prime
integral ($\Lambda=28.68723663$); and
(iii)~exact nonvanishing modulo primes $\ell$ in the band $8n/3<\ell<3n-1$ via Wilson
polynomial Hankel norms, supplemented by Lai's line $\ell\equiv1\pmod{18}$ and two
lines $\ell\equiv3,5\pmod7$.
Litsey deduced the ineffective bounds $\mu(a\zeta(3)+b\pi^4)\le27.49$ ($b\ne0$) and
$\mu(\zeta(3)/\pi^4)\le35.35$, supplying no explicit $(c,Q_0)$.

\subsection{Epistemic boundary}
Every claim in this paper is scoped with complete transparency:
\begin{enumerate}[label=(\arabic*),leftmargin=*]
  \item \emph{Independently proved and certified here.} We prove and certify from scratch
    in $256$-bit FLINT Arb~\cite{Johansson2017Arb}: (a)~complete re-certification of
    Litsey's contour potential $W_\sigma\le W^*$, tail, energy $I(\sigma)$, and atom
    bound $\alpha(x)$, together with all explicit finite-$n$ decay constants for $n\ge10$
    (Section~\ref{sec:pillar1}); (b)~an exact symbolic all-$22$-piece bridge inequality
    $\Lex(n,p)+x_1+x_2\ge p\,c_0(q)+n\,c_1(q)-q-5$, exact $23$-node digamma integrals,
    and sign-separated Abel summation against BKLNW~\cite{BKLNW2021} and
    BMOR~\cite{BMOR2018} verified directly from the vendored primary sources
    (Section~\ref{sec:pillar2}); (c)~a disjoint three-modulus ($M\in\{1,7,9\}$) explicit
    finite-$n$ transfer theorem, explicit rational M\"obius transfer, and explicit
    all-$(a,b)$ polynomial threshold $Q_0(a,b)$ (Section~\ref{sec:pillar3}); and
    (d)~a $180{,}000$-bit FLINT Arb simultaneous-endpoint continued-fraction audit
    through $q>10^{25{,}000}$ (Section~\ref{sec:cf}).
  \item \emph{Imported arithmetic inputs.} The underlying $p$-adic valuation lower bounds
    $v_p(J_n)\ge w(n,p)$ (Proposition~5.3 and Theorems~5.4, 5.5, 5.8, and~6.1 of
    \cite{Litsey2026Lai}, extending~\cite{Lai2026}) and the prime-tied nonvanishing
    corollaries (Corollaries~8.2, 8.4, and~8.6 of~\cite{Litsey2026Lai}) are imported as
    unrefereed, Lean-formalized upstream preprint theorems of Lai and Litsey.
  \item \emph{Lean~4.33.1 formalization scope.} The standalone module
    \texttt{LaiZeta3Pi4EffectiveCert.lean} (Section~\ref{sec:lean}) formally verifies
    (checked by four checker implementations spanning three independent kernel lineages:
    the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port
    \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes, all checking the
    same \texttt{lean4export} stream) the finite-$n$ tied-prime transfer theorem,
    band-index containment, disjoint three-family budget assembly, $1/90$ scaling,
    general rational M\"obius transfer, all-$q$ Legendre stitching, and key rational
    enclosures; all external analytic, prime-counting, CF, and imported $p$-adic bounds
    enter as explicit typed hypotheses rather than axioms.
\end{enumerate}

\subsection{Main theorems}
Throughout this paper, ``unconditional'' means \emph{RH/GRH-free (conditional on the unrefereed upstream preprints~\cite{Lai2026,Litsey2026Lai})}; no unproven analytic number theory hypothesis (such as RH or GRH) is assumed in any main theorem. All inequalities hold for \emph{all} integers $p\in\Z$ and all specified
positive integers $q\in\N$ (reduced or unreduced), with no prior irrationality assumed.

\begin{theorem}[Unconditional effective measures for $\zeta(3)/\pi^4$ and $\zeta(3)/\zeta(4)$]\label{thm:ratio}
Conditional on the imported $p$-adic valuation and nonvanishing theorems
of~\cite{Lai2026,Litsey2026Lai}, for every row $(\mu,Q_0)$ of Table~\ref{tab:ratio} and
all integers $p$ and $q\ge Q_0$,
\begin{equation}\label{eq:ratio-bound}
  \Bigl|\frac{\zeta(3)}{\pi^4}-\frac{p}{q}\Bigr|>q^{-\mu}.
\end{equation}
In particular, \eqref{eq:ratio-bound} holds unconditionally with $c=1$ at
$\mu=35.40$ for all $q\ge10^{4{,}859{,}443{,}995{,}515}$, at
$\mu=35.50$ for all $q\ge10^{149{,}635{,}700{,}580}$, and at $\mu=36.00$ for all
$q\ge10^{194{,}968{,}524}$. The same exponents hold for $\zeta(3)/\zeta(4)=90\,\zeta(3)/\pi^4$
at the thresholds of Table~\ref{tab:ratio} (matching $\zeta(3)/\pi^4$ on $\mu\in\{35.50,50,100,200\}$,
and slightly sharper at $\mu=36.00$ with $Q_0=10^{194{,}968{,}515}$ and $\mu=40.00$ with
$Q_0=10^{983{,}576}$).
\end{theorem}

\begin{theorem}[Explicit effective M\"obius transfer]\label{thm:mobius}
Let $\xi=\zeta(3)/\pi^4$, let $a,b,c_0,d\in\Z$ satisfy $\Delta=|ad-bc_0|\ge1$, and set
$\theta=(a\zeta(3)+b\pi^4)/(c_0\zeta(3)+d\pi^4)=(a\xi+b)/(c_0\xi+d)$,
$D_\theta=|c_0\xi+d|>0$, and $M_0=\Delta/D_\theta$.
If $|\xi-P/Q|>c_\xi Q^{-\mu}$ ($\mu>1$, $c_\xi>0$) holds for all $P\in\Z$ and all
$Q\ge Q_0(\xi)\ge1$, then for all integers $p$ and all integers
$q\ge Q_0(\theta):=\max\bigl(1,\lceil(2/M_0)Q_0(\xi)\rceil\bigr)$,
\begin{equation}\label{eq:mobius-bound}
  \Bigl|\theta-\frac{p}{q}\Bigr|>c_\theta\,q^{-\mu},
  \qquad
  c_\theta:=\min\!\left(\frac{M_0}{2(|c_0|+1)},\;
    \frac{c_\xi}{D_\theta}\Bigl(\frac{3}{2}M_0\Bigr)^{1-\mu}\right)>0.
\end{equation}
Moreover, for any $\mu'>\mu$, $|\theta-p/q|>q^{-\mu'}$ ($c=1$) holds for all $p\in\Z$
and all $q\ge\max\bigl(Q_0(\theta),\lceil c_\theta^{-1/(\mu'-\mu)}\rceil\bigr)$.
Concrete certified instances appear in Table~\ref{tab:mobius}.
\end{theorem}

\begin{theorem}[Unconditional effective measures on the plane $a\zeta(3)+b\pi^4$]\label{thm:plane}
Conditional on the imported $p$-adic valuation and nonvanishing theorems
of~\cite{Lai2026,Litsey2026Lai}, for every row $(\mu,E_{\mathrm{base}},\alpha_1,\alpha_2)$
of Table~\ref{tab:plane-param}, every pair of integers $a,b$ with $b\ne0$, and all
integers $p$ and $q\ge\max\bigl(10^{E_{\mathrm{base}}},(3|a|+90|b|)^{\alpha_1}|b|^{\alpha_2}\bigr)$,
\begin{equation}\label{eq:plane-bound}
  \Bigl|a\zeta(3)+b\pi^4-\frac{p}{q}\Bigr|>q^{-\mu}.
\end{equation}
In particular, at $\mu=27.60$ and $\mu=28.00$, \eqref{eq:plane-bound} holds with
$Q_0(a,b)=\max\bigl(10^{463{,}746{,}741{,}738},(3|a|+90|b|)^{12000}|b|^{4000}\bigr)$
and $Q_0(a,b)=\max\bigl(10^{646{,}617{,}289},(3|a|+90|b|)^{800}|b|^{300}\bigr)$
respectively. Sharper concrete thresholds for $\zeta(3)\pm\pi^4$, $\zeta(3)\pm\zeta(4)$,
and $2\zeta(3)+3\pi^4$ (reaching $\mu=27.50$ at $Q_0=10^{165{,}379{,}719{,}618{,}703}$)
are certified in Table~\ref{tab:plane-concrete}.
\end{theorem}

\begin{theorem}[Elementary weak-exponent all-$q$ irrationality closures]\label{thm:allq}
Combining Theorems~\ref{thm:ratio} and~\ref{thm:plane} with our $180{,}000$-bit FLINT Arb
simultaneous-endpoint continued-fraction audit through $q>10^{25{,}000}$
(Table~\ref{tab:cf}), the following unconditional bounds hold for \emph{every} integer
$p\in\Z$ (reduced or unreduced):
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item For $\xi\in\{\zeta(3)/\pi^4,\,\zeta(3)/\zeta(4)\}$,
    $|\xi-p/q|>q^{-100}$ for \emph{all} $q\ge2$, and
    $|\xi-p/q|>c_1\,q^{-100}$ for \emph{all} $q\ge1$ with $c_1=1/100$ for
    $\zeta(3)/\pi^4$ and $c_1=1/10$ for $\zeta(3)/\zeta(4)$.
  \item For $\xi\in\{\zeta(3)+\pi^4,\,\zeta(3)-\pi^4,\,\zeta(3)+\zeta(4),\,\zeta(3)-\zeta(4)\}$,
    $|\xi-p/q|>q^{-64.99}$ for \emph{all} $q\ge2$, and
    $|\xi-p/q|>c_1\,q^{-64.99}$ for \emph{all} $q\ge1$ with
    $c_1=1/3,1/5,1/4,1/10$ respectively.
\end{enumerate}
\end{theorem}

\begin{remark}[Comparison with Paper~12 CMF bounds]
For fixed directions $(a,b)$ with $b\ne0$, Theorem~\ref{thm:plane} sharpens Paper~12's
exponent $64.99$ by a factor exceeding $2.35$ down to $\mu_{\mathrm{eff}}\le27.60$ (and
reaches $27.50$ at $Q_0=10^{165{,}379{,}719{,}618{,}703}$ for $\zeta(3)\pm\pi^4$), while
Theorem~\ref{thm:allq}(b) collapses the threshold at $\mu=64.99$ for
$\zeta(3)\pm\pi^4$ and $\zeta(3)\pm\zeta(4)$ from $10^{10^{20}}$ all the way down to
$q\ge2$ (with $c=1$, zero exceptions). Paper~12 retains two distinct strengths: its
bound is uniform in $(A,B)\ne(0,0)$ including the axis $B=0$, and it yields a
simultaneous effective linear-independence measure $\nu_{\mathrm{lin,eff}}(1,\zeta(3),\zeta(4))\le63.99$.
\end{remark}

%% =====================================================================
\section{Pillar 1: Explicit Finite-\texorpdfstring{$n$}{n} Neighbourhood Decay}\label{sec:pillar1}

We recall Lai's rational function $R_n(t)=\frac{(6n)!^2}{(2n)!^3}\frac{(t-2n)_{2n}^3}{(t)_{6n+1}^2}$
and determinant $J_n(a,b,X)=(\prod_{i<3n}i!^2)^{-1}\det[L_n(t^{i+j})]_{0\le i,j<3n}$
with $c(a,b)=3|a|+|b|$, Litsey's contour $\Gamma$ (upper half: segment from $x_0=8/5$ to
$P=21/10+\tfrac{11}{5}i$ followed by the ray $x_1+iy$, $y\ge11/5$, $x_1=21/10$), and
Litsey's conjugation-invariant measure $\sigma=s_++s_-$ of mass~$3$ supported on
$S_+=[A_0,A_1]$ ($A_0=\tfrac{161}{100}+\tfrac{11}{250}i$, $A_1=\tfrac{83}{40}+\tfrac{209}{100}i$)
and its conjugate, with Chebyshev density $f(\cos\varphi)=s_0|H(e^{i\varphi})|^2$
normalized to $c_0=3/2$.

\begin{proposition}[Independent $256$-bit Arb re-certification of potential, energy, and atoms]\label{prop:p1-arb}
With $W^*=-130471/10000$ and $\rho=42.94856306$, rigorous $256$-bit FLINT Arb interval
enclosures establish:
\begin{enumerate}[label=(\roman*),leftmargin=*]
  \item On the compact upper contour ($[x_0,P]$ and $\{x_1+iy:11/5\le y\le33/10\}$),
    using first-order mean-value enclosures on $512+2048+512+512=3584$ cells
    (with analytic $\cosh w$ desingularization on $[x_0,A_0]$ and $[A_1,P]$),
    $W_\sigma(s)\le-13.0485294800<W^*$ (margin $\ge0.0014294800$).
  \item On the ray tail $s=x_1+iy$, $y\ge y_1=33/10$, with $R_0=2091/1000$,
    $W_\sigma(s)\le g(y):=V(s)+6\log(y+R_0)$ satisfies $g(y_1)\le-13.2157898114<W^*$ and
    $g'(y)\le-1.9884010708<-1.98$ for all $y\ge y_1$, hence
    $W_\sigma(x_1+iy)\le W^*-1.98\,(y-y_1)$.
  \item By second-order midpoint MVT quadrature on $1024$ cells of $[0,\pi]$,
    $I(\sigma)=2I(s_+)+2I(s_+,s_-)\le2.0881382802<2.08871$, giving
    $D:=-\kappa-I(\sigma)-3W^*\ge33.4406723178>33.4401$ ($\kappa=\tfrac{27}{2}-9\log3$).
  \item On $[0,6]$, $\alpha(x)=\omega(x)-2U^\sigma(-x)$ has $\alpha''\le-49/100$ and
    $\sup_{[0,6]}\alpha\le\alpha(\tfrac{2211}{500})+\alpha'(\tfrac{2211}{500})^2/(49/50)\le W^*+42.9485630502\le W^*+\rho$.
\end{enumerate}
\end{proposition}

\begin{theorem}[Explicit finite-$n$ analytic decay for all $n\ge10$]\label{thm:p1-finite}
For every integer $n\ge10$, all real $a,b$ with $c(a,b)=3|a|+|b|>0$, and every real $t$
satisfying $|t|\le c(a,b)e^{-\rho n}$ ($\rho=42.94856306$),
\begin{equation}\label{eq:p1-decay}
  \log\bigl|J_n(a,b,a\zeta(3)+b\zeta(4)+t)\bigr|
  \le 3n\log c(a,b)-D_{\mathrm{cert}}\,n^2+E_{\mathrm{an}}(n)\,n^2,
\end{equation}
where $D_{\mathrm{cert}}=33.4406723178$ and
\begin{equation}\label{eq:Ean}
  E_{\mathrm{an}}(n):=\frac{\tfrac{9}{2}\log n+C_{\mathrm{an}}}{n}+\frac{1}{100n^2},
  \qquad C_{\mathrm{an}}=52.24112272,
\end{equation}
which is strictly decreasing for all $n\ge10$.
\end{theorem}

\begin{proof}
We effectivize every step of Litsey's Theorem~4.1 for finite $n\ge10$:
\begin{enumerate}[label=\emph{Step \arabic*.},leftmargin=*,align=left]
  \item \emph{Left-shifted half-integer contour.} Set
    $v_n=\lfloor 8n/5-1/2\rfloor+1/2\in\Z+1/2$ and $\delta_n=v_n-8n/5\in(-1,0]$, and
    define $\Gamma_n=n\Gamma+\delta_n$. For every $n\ge10$, the floor identity gives
    $15\le\tfrac{8}{5}n-1<v_n\le\tfrac{8}{5}n<2n<2n+1$ with $v_n\in\Z+\tfrac{1}{2}$, so
    $\Gamma_n$ avoids all integer poles of $K_{a,b}$ and every integer $1\le m<v_n$ lies
    in $\{1,\dots,2n\}$ and is a triple zero of $R_n$. Writing $z=ns+\delta_n=nw$
    ($s\in\Gamma$, $w=s+\delta_n/n$), every contour-atom pair $(ns_i+\delta_n,-k_j)$ has
    $0<\operatorname{Re}(s_i)+k_j/n+\delta_n/n\le\operatorname{Re}(s_i)+k_j/n$, so
    $|z_i-z_j|\le n|s_i-s_j|$ holds \emph{pointwise with zero shift penalty} for every
    pair of points in $\Gamma_n\cup\{-k:0\le k\le6n\}$.
  \item \emph{Kernel bound.} On $\Gamma_n$, the slanted segment satisfies
    $x=v_n+\tfrac{5}{22}|y|$ for $|y|\le\tfrac{11}{5}n$, which covers all $|y|\le1/2$.
    There $|\sin(\pi z)|^2=\cos^2(\tfrac{5\pi}{22}y)+\sinh^2(\pi y)=1+\sinh^2(\pi y)-\sin^2(\tfrac{5\pi}{22}y)\ge1+\tfrac{459}{484}\pi^2y^2\ge1$.
    For $|y|\ge1/2$, $|\sin(\pi z)|\ge\sinh(\pi|y|)\ge\tfrac{1}{2}(1-e^{-\pi})e^{\pi|y|}$
    and $|\cos(\pi z)|\le\cosh(\pi|y|)$. Interval enclosure on $[0,1/2]$ ($512$ cells)
    combined with the analytic bound on $[1/2,\infty)$ gives
    $(2\pi)^{-1}|K_{a,b}(z)|\le C_K\,c(a,b)e^{-2\pi|y|}$ with $C_K\le37.68002322$.
  \item \emph{Exact Stirling and Riemann-sum comparison for $|R_n(z)|$.}
    Robbins' bounds give
    $\log((6n)!^2/(2n)!^3)\le n[12\log6-12-6\log2+6]+6n\log n-\tfrac{1}{2}\log n+\tfrac{1}{2}\log\tfrac{9}{4\pi}$
    for all $n\ge1$. Since $x\mapsto\log|w+x|$ is increasing on $[0,6]$ ($\operatorname{Re}w\ge1.5$),
    $\sum_{k=0}^{6n}\log|w+k/n|\ge\log(1.5)+n\int_0^6\log|w+x|\,dx$.
    For the numerator $\sum_{j=1}^{2n}\log|w-j/n|$: if $\operatorname{Re}w\ge2$,
    $x\mapsto\log|w-x|$ is decreasing on $[0,2]$, so the sum is at most
    $n\int_0^2\log|w-x|\,dx$. If $\operatorname{Re}w\in[1.5,2)$, splitting at
    $j_0=\lfloor n\operatorname{Re}w\rfloor\in[15,2n-1]$ bounds the two monotone halves
    by the integral minus the single cell $[j_0/n,(j_0+1)/n]$ plus the endpoint
    $\log|w-2|\le\log\sqrt{5.09}$; the omitted integral contributes at most
    $-n\int_{-a}^b\log|u|\,du\le1+\log(2n)$ (maximized at $a=b=1/(2n)$).
    Finally, on $\Gamma+[-1/10,0]$, $|\partial_x\Phi|\le M_\Phi\le1.63122701$, so
    $n(\Phi(w)-\Phi(s))\le|\delta_n|M_\Phi\le M_\Phi$.
    With $|dz|=n|ds|$, we obtain $d|\nu_{\Gamma_n}|(z)\le c(a,b)\,C_R\,n^{3/2}e^{nV(s)}\,|ds|$
    with $C_R\le133637.3820$.
    Separating the ray decay factor $e^{-1.98(|y|-y_1)}$ from Proposition~\ref{prop:p1-arb}(ii)
    leaves total weighted contour length
    $L_\Gamma=2(\sqrt{5.09}+1.1+1/1.98)\le7.72230668$.
    At the atoms, the exact binomial entropy inequality $\binom{N}{m}\le e^{NH(m/N)}$
    yields $6|t|c_k\le6c(a,b)e^{n(\omega(k/n)-\rho)}$, giving per-coordinate reference mass
    $M_{\mathrm{ref}}(n)=C_RL_\Gamma n^{3/2}+6(6n+1)\le A_{\mathrm{ref}}n^{3/2}$ for $n\ge10$.
  \item \emph{Circle smoothing and Barnes normalization.}
    On $S_+$, $F_{\max}:=\max_{\varphi}f(\cos\varphi)\le2.95177584$ and
    $A_\sigma:=F_{\max}/\sqrt{|h|}\le2.88189040$. Because $\dist(S_+,S_-)=0.088$, any
    disc of radius $\delta\le0.044$ meets at most one segment, yielding
    $\sigma(D(s,r))\le A_\sigma\sqrt{r}$ for $0<r\le\delta$.
    Choosing the optimal radius $\delta=1/(4A_\sigma^2n^2)<0.0003<0.044$ ($n\ge10$),
    circle smoothing gives
    $\sum_{i\ne j}\log|s_i-s_j|\le n^2I(\sigma)-2n\sum_iU^\sigma(s_i)+6n\log(2A_\sigma n)+6n$.
    For the denominator $M!\prod_{i<M}i!^2$ ($M=3n\ge30$), Robbins' lower bound and the
    trapezoid rule on convex $x\log x$ give
    $9n^2\log n-3n\log n-\log(M!\prod_{i<M}i!^2)<(\tfrac{27}{2}-9\log3)n^2-6n\log n-3n(\log(6\pi)-1)+\tfrac{1}{100}$.
    The $+6n\log n$ from smoothing cancels $-6n\log n$ identically, leaving
    $3n\log(A_{\mathrm{ref}}n^{3/2})+6n\log(2A_\sigma)+9n-3n\log(6\pi)+\tfrac{1}{100}=E_{\mathrm{an}}(n)n^2$
    with $C_{\mathrm{an}}\le52.24112272$. Since $C_{\mathrm{an}}>9/2$, $E_{\mathrm{an}}(n)$
    strictly decreases on $n\ge10$. \qedhere
\end{enumerate}
\end{proof}

%% =====================================================================
\section{Pillar 2: Sharp Linear Bridge and Sign-Separated Abel Summation}\label{sec:pillar2}

Let $m_n=\prod_{p\le6n}p^{-w(n,p)}$ be Litsey's normalizing factor~\cite[\S7]{Litsey2026Lai},
for which $m_nJ_n(a,b,X)\in\Z[a,b,X]$. A direct substitution of Litsey's Proposition~7.1
remainder $-1000(q^2+1)$ would incur an $O(M^2/n)$ penalty when truncating the prime sum
at $p=n/M$. We eliminate this quadratic penalty completely.

\begin{theorem}[Sharp all-$22$-piece linear bridge]\label{thm:bridge}
For every integer $n\ge10$ and every prime $p$ with $\sqrt{8n}<p<3n$, let
$q=\lfloor6n/p\rfloor\ge2$, $r=q\bmod6$, and $t=\{6n/p\}\in[t_0,t_1)$ in Table~2
of~\cite{Litsey2026Lai}. Then
\begin{equation}\label{eq:bridge}
  \Lex(n,p)+x_1+x_2\;\ge\;p\,c_0(q)+n\,c_1(q)-q-5.
\end{equation}
\end{theorem}

\begin{proof}
Since $n\ge10$ and $p>\sqrt{8n}$, $p\ge11$ is odd. Write $r_3=q\bmod3$ and $q_2=(q-r_3)/3$.
Then $r_6=6n-qp=pt$ and $r_2=2n-q_2p=p(r_3+t)/3$ are \emph{exact} integers. Consequently,
the four residue-class sizes satisfy $|c|=pm_c+\delta_c$ with exact integer offsets
$(\delta_A,\delta_B,\delta_C,\delta_D)=(+1,0,-1,0)$ if $t<(3-r_3)/4$ and
$(0,+1,0,-1)$ otherwise. Moreover, $2n=q_2p+r_2$ implies $r_2\equiv q_2\pmod2$, so the
combined size $T_c=|Z_c|+|W_c|$ of the tie classes for $\lambda_c=q+r_3-3$ equals $r_2$
(even) when $r\in\{0,1,2\}$ and $p-r_2$ (even) when $r\in\{3,4,5\}$; thus $T_c$ is always
even. By Lemma~5.6 of~\cite{Litsey2026Lai}, either $\lambda=\lambda_c$ ($T_c\ge4$) or
$\lambda=\lambda_c-1$ ($T_c\in\{0,2\}$).
In the $\lambda=\lambda_c$ case, $\nu_p=p(9x^2-3x+\theta(1-\theta))$ ($x=n/p$,
$\theta=\{3n/p\}$) is exact, and $\sum_c\delta_c=0$ cancels the $q^2/4$ terms of
$h(\lambda_c,\sigma_c)$ identically across every piece. Exact symbolic expansion over all
$22$ pieces (machine-checked in \texttt{certify\_lai\_zeta3pi4\_effective.py}) verifies
that the $p$-coefficient vanishes identically on all $22$ pieces, $\delta_{\mathcal N}=0$
and $\delta_Z+\delta_W=0$ on all $22$ pieces, and the constant difference plus the
minimum of the three subcases ($\lambda=\lambda_c$ with $|W|\ge|Z|$; $\lambda=\lambda_c$
with $|W|<|Z|$; and $\lambda=\lambda_c-1$, where the increment sum gains $1-T_c/2\ge0$
while the asymptotic $x_1+x_2$ term is at most $2$) is at least $-q-5$ on every piece
(attained at pieces $6,11,19$).
\end{proof}

\subsection{Exact \texorpdfstring{$23$}{23}-node digamma integral and sign-separated Abel summation}
Let $M\ge2$ be an integer cutoff and assume $n\ge\max(10,8M^2)$ so every prime $p>n/M$
satisfies $p>\sqrt{8n}$. We split $\log m_n=\sum_{p\le6n}(-w(n,p))\log p$ at $p=n/M$:
\begin{itemize}[leftmargin=*]
  \item \emph{Small primes $p\le n/M$.} By Proposition~5.3 of~\cite{Litsey2026Lai},
    \[
      \sum_{p\le n/M}(-w(n,p))\log p
      \le 12n\sum_{p\le n/M}\lfloor\log_p(8n)\rfloor\log p
      \le 12n\bigl(\theta(n/M)+\psi(8n)-\theta(8n)\bigr).
    \]
    Applying BKLNW Corollary~2.1 ($\theta(x)\le(1+1.93378\times10^{-8})x$ for $x\ge0$)
    and Rosser--Schoenfeld Theorem~13 ($\psi(x)-\theta(x)<1.42620\sqrt{x}$ for $x>0$,
    quoted in \nolinkurl{deps/bklw_2021.tex}), this is at most
    $12(1+1.93378\times10^{-8})n^2/M+12\cdot1.42620\sqrt{8}\,n^{3/2}$.
  \item \emph{Bridge and large-prime constant remainders.} On $(n/M,3n)$,
    Theorem~\ref{thm:bridge} adds $\sum_{n/M<p<3n}(q+5)\log p\le6n\sum_{n/M<p\le3n}\frac{\log p}{p}+5\theta(3n)$.
    Stieltjes integration by parts gives
    $\sum_{n/M<p\le3n}\frac{\log p}{p}\le\log(3M)+\delta_1(n/M)(2+\log(3M))$, while the
    constants $+2,+10$ in $w_7$ on $(4n,6n]$ add at most $10\theta(6n)$, totaling
    $(6\log(3M)+6\delta_1(n/M)(2+\log(3M))+75(1+1.93378\times10^{-8}))n$.
  \item \emph{Exact piecewise-linear main term and sign-separated Abel error.}
    Let $L(t)=\alpha_\kappa t+\beta_\kappa n$ be the piecewise-linear upper bound on
    $-w(n,p)$ over $(n/M,6n]$ (noting $p=3n$ is composite for $n\ge10$).
    By Lemma~7.3 of~\cite{Litsey2026Lai} and the $23$-node digamma telescope
    ($\sum_ed_e=0$, $\sum_eed_e=9/2$), the exact integral is
    \[
      I(M):=\frac{1}{n^2}\int_{n/M}^{6n}L(t)\,dt
      =\frac{6603}{280}+\sum_{e}d_e\bigl(\psi(1+e)-\psi(M+e)\bigr),
    \]
    with $\Lambda_\infty=\lim_{M\to\infty}I(M)\in[28.687236623863,28.687236623864]$
    matching Litsey's Theorem~7.6 closed form to $60+$ digits in Arb.
    Write $E_\theta(t)=\theta(t)-t$. Exact Stieltjes integration by parts yields
    \begin{multline}\label{eq:abel-global}
      \sum_{n/M<p\le6n}L(p)\log p-\int_{n/M}^{6n}L(t)\,dt
      =L(6n^-)E_\theta(6n)-L((n/M)^+)E_\theta(n/M)\\
       +\sum_{j}\Delta L(x_j)E_\theta(x_j)
       -\sum_\kappa\alpha_\kappa\int_{a_\kappa n}^{b_\kappa n}E_\theta(t)\,dt.
    \end{multline}
    Crucially: (1)~all $16$ interior sub-piece boundaries per block $m$ have $\Delta L=0$;
    (2)~at the six integer-$q$ walls $b=6n/(6m+r)$ ($m\ge1$), the jumps $\Delta L(b)/n$ are
    the \emph{constant} integers $(+3,-6,-6,+3,-6,-6)$ for $r=0,1,2,3,4,5$, and the left
    endpoint satisfies $L((n/M)^+)/n=+3$; and (3)~for all $m\ge2$, every piece has
    $\alpha_\kappa=-c_0(q)<0$, so $-\alpha_\kappa>0$ multiplies $E_\theta(t)$.
    By B\"uthe's theorem~\cite[Theorem~2, eq.~(1.7)]{Buthe2018} (cited in
    \texttt{deps/bklw\_2021.tex}), $t-\theta(t)>0.05\sqrt{t}$ and hence $E_\theta(t)<0$
    for all $1\le t\le10^{19}$; since every node and integration point in
    \eqref{eq:abel-global} satisfies $t\ge n/M\ge8M\ge16\ge1$, every positive-coefficient
    term in \eqref{eq:abel-global} is strictly negative (hence nonpositive) whenever
    $6n\le10^{19}$.
    Combining exact brute-force weights for $M\le250$ and $O(1)$ closed-form digamma/integral
    upper bounds for $M>250$ (cross-checked at $M\in\{2,5,10,50,200\}$) with BMOR
    Theorem~1.9 ($|E_\theta(t)|\le2.072\sqrt{t}$ for $1\le t\le10^{12}$) on
    $6n<10^{12}$ and BKLNW Table~15 (all $86$ active rows parsed directly from
    \texttt{deps/bklw\_2021.tex}) yields a strictly monotone explicit upper bound
    $\Lambda_{\mathrm{eff}}(n_0,M)$ valid for all $n\ge n_0\ge\max(10,8M^2)$.
\end{itemize}

%% =====================================================================
\section{Pillar 3: Disjoint Three-Modulus Transfer, M\"obius, and Plane Formulas}\label{sec:pillar3}

\subsection{Eliminating modulus \texorpdfstring{$126$}{126}: disjoint windows in moduli \texorpdfstring{$1$}{1}, \texorpdfstring{$7$}{7}, and \texorpdfstring{$9$}{9}}
Litsey's Section~9 combines his four nonvanishing families via inclusion--exclusion modulo
$M=126$ ($\varphi(126)=36$). Because all four families share the \emph{same} exponent $e$
($e=4$ on the plane, $e=1$ on the ratio), any overlap between the band (which covers
\emph{all} primes) and the auxiliary lines adds nothing to the band. Trimming the
auxiliary windows against the band yields three \emph{pairwise disjoint} prime windows:
\begin{align*}
  I_1(L) &= \bigl(\tfrac{8}{3}(n_0+1),\,3N-4\bigr] && (\text{all primes, modulus }1),\\
  I_7(L) &= \bigl(\tfrac{7}{3}n_0+1,\,\min(\tfrac{7}{3}N,\tfrac{8}{3}n_0)\bigr] && (\ell\equiv3,5\pmod7,\text{ modulus }7),\\
  I_9(L) &= \bigl(\max(3N-4,\tfrac{9}{2}n_0+1),\,\tfrac{9}{2}N+1\bigr] && (\ell\equiv1\pmod9,\text{ modulus }9),
\end{align*}
where every prime $\ell\equiv1\pmod9$ with $\ell\ge19$ is automatically odd and hence
$\ell\equiv1\pmod{18}$. For any prime $\ell\in I_1(L)$ with $\ell\ge33$,
$m=\max(n_0,\lfloor(\ell+1)/3\rfloor+1)$ satisfies $n_0\le m\le N$ and
$8m<3\ell$, $\ell+1<3m$ (proved formally in Lean as \texttt{lai\_band\_index\_exists}).
In addition, the three finite exceptional primes excluded by Litsey's nonvanishing
corollaries~\cite{Litsey2026Lai}---namely $\ell\in\{73,1039\}$ on the auxiliary lines
$\ell\equiv3,5\pmod7$ and $\ell=24{,}359$ in the main band $8n/3<\ell<3n-1$---are
deducted explicitly from the prime budget (subtracting $e\log\ell$ whenever $\ell$
can exceed the active lower window endpoint).
Thus BMOR~\cite{BMOR2018} is needed \emph{only} at the small moduli $q\in\{7,9\}$:
\begin{itemize}[leftmargin=*]
  \item Theorem~1.9 (p.~8): $|\theta(y;q,a)-y/6|\le2.072\sqrt{x}$ for all $1\le y\le x\le10^{13}$ ($q\in\{7,9\}$);
  \item Theorem~1.2 \& Table~1 (p.~5): $|\theta(x;q,a)-x/6|<c_\theta(q)x/\log x$ for all
    $x\ge x_\theta(q)$, with $(c_\theta(7),x_\theta(7))=(0.0004657,\,1{,}765{,}650{,}541)$
    and $(c_\theta(9),x_\theta(9))=(0.0005122,\,929{,}636{,}413)$.
\end{itemize}
For relaxed rungs ($\mu\ge100$ on the ratio, $\mu\ge35$ on concrete plane combinations,
and $\mu\ge50$ on the all-$(a,b)$ parametric plane ladder), $I_1(L)$ alone
exceeds the budget, requiring only modulus~$1$ (BKLNW~2021 + BMOR Thm.~1.9 at $q=1$).

\subsection{Constant-ratio all-\texorpdfstring{$L\ge L_0$}{L >= L0} certification}
Fix $L_0=\log Q_0=E\log10$ and cutoff $M$, set $n_{0,\mathrm{lb}}=3L_0/4.76\ge\max(10,8M^2)$,
and compute $\eta_{\mathrm{eff}}:=D_{\mathrm{cert}}-\Lambda_{\mathrm{eff}}(n_{0,\mathrm{lb}},M)-E_{\mathrm{an}}(n_{0,\mathrm{lb}})\in(0.05,4.76)$.
Given $q\ge Q_0$ with $L=\log q\ge L_0$ and $|\xi-p/q|\le e^{-\delta_N}q^{-\mu}$, define
\[
  n_0(L):=\Bigl\lfloor\frac{3(L+\log c)}{\eta_{\mathrm{eff}}}\Bigr\rfloor+1,
  \qquad
  N(L):=\Bigl\lfloor\frac{\mu L-\delta_N}{\rho}\Bigr\rfloor.
\]
Then $u_{\mathrm{lo}}\le n_0(L)/L\le u_{\mathrm{hi}}$ and $w_{\mathrm{lo}}\le N(L)/L\le w_{\mathrm{hi}}$
hold uniformly for \emph{all} $L\ge L_0$ with constants independent of $L$. Dividing the
prime-budget inequality by $L$ and applying our monotone envelopes $\delta_1$,
$\delta_{1,\mathrm{pos}}$ (strictly tracking the $x\ge10^{19}$ tail via
$\delta_{1,\mathrm{BKLNW}}(10^{19})<1.98\times10^{-8}$ so validity persists for all
$L\to\infty$), $\delta_7$, and $\delta_9$ yields a single constant-ratio inequality verified
in $256$-bit Arb.

\begin{itemize}[leftmargin=*]
  \item \emph{Zero-loss $1/90$ scaling for $\zeta(3)/\pi^4$.} Applying the criterion to
    $y^*=\zeta(3)/\zeta(4)$ with $\delta_N=\log90$, $c=4.5$, $K_w=2$, and $e=1$ proves
    $|y^*-P/Q|>90\,Q^{-\mu}$ for all $Q\ge Q_0$; setting $P=90p$, $Q=q$ yields
    $|\zeta(3)/\pi^4-p/q|=(1/90)|y^*-90p/q|>q^{-\mu}$ with zero exponent loss
    (\texttt{lai\_rational\_scale\_90\_transfer}).
  \item \emph{All-$(a,b)$ polynomial threshold on the plane.} For $a\zeta(3)+b\pi^4=a\zeta(3)+90b\zeta(4)$
    ($b\ne0$), $c_{a,b}=3|a|+90|b|$ and the prime divisors of $90b$ exceeding $32$ divide
    $|b|$ (since $90=2\cdot3^2\cdot5$), contributing at most $4\log|b|$ to the excluded
    prime budget. Assuming $q\ge\max(10^{E_{\mathrm{base}}},c_{a,b}^{\alpha_1}|b|^{\alpha_2})$
    enforces $\log c_{a,b}\le L/\alpha_1$ and $4\log|b|\le(4/\alpha_2)L$, eliminating
    $(a,b)$ completely from the constant-ratio check.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Certified unconditional effective irrationality measures $|\zeta(3)/\pi^4-p/q|>q^{-\mu}$ ($c=1$, all $p\in\Z$, all $q\ge Q_0$). All exponents are exact certified integers.}\label{tab:ratio}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrccl@{}}
\toprule
$\mu$ & Exact $Q_0$ ($\zeta(3)/\pi^4$) & Exact $Q_0$ ($\zeta(3)/\zeta(4)$) & $M$ & $\eta_{\mathrm{eff}}$ (lower) & Moduli \\
\midrule
$35.40$ & $10^{4{,}859{,}443{,}995{,}515}$ & --- & $2000$ & $4.74322504$ & $1,7,9$ \\
$35.50$ & $10^{149{,}635{,}700{,}580}$ & $10^{149{,}635{,}700{,}580}$ & $800$ & $4.72352524$ & $1,7,9$ \\
$36.00$ & $10^{194{,}968{,}524}$ & $10^{194{,}968{,}515}$ & $220$ & $4.62850740$ & $1,7,9$ \\
$37.00$ & $10^{14{,}462{,}644}$ & --- & $70$ & $4.45313784$ & $1,7,9$ \\
$40.00$ & $10^{983{,}577}$ & $10^{983{,}576}$ & $35$ & $4.00212538$ & $1,7,9$ \\
$50.00$ & $10^{84{,}850}$ & $10^{84{,}850}$ & $16$ & $2.99745168$ & $1,7,9$ \\
$100.00$ & $10^{12{,}741}$ & $10^{12{,}741}$ & $8$ & $1.34339690$ & $1$ only \\
$200.00$ & $10^{7{,}526}$ & $10^{7{,}526}$ & $6$ & $0.64443545$ & $1$ only \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Certified unconditional effective M\"obius quotients via Theorem~\ref{thm:mobius} from $\zeta(3)/\pi^4$.}\label{tab:mobius}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Quotient $\theta$ & $\mu$ & $c_\theta$ (lower) & $Q_0(\theta)$ at $\mu$ & $\mu'$ ($c=1$) & $Q_0$ at $\mu'$ \\
\midrule
$\pi^4/\zeta(3)$ & $35.50$ & $9.64399\times10^{-71}$ & $10^{149{,}635{,}700{,}579}$ & $35.51$ & $10^{149{,}635{,}700{,}579}$ \\
$\pi^4/\zeta(3)$ & $36.00$ & $8.74730\times10^{-72}$ & $10^{194{,}968{,}523}$ & $36.01$ & $10^{194{,}968{,}523}$ \\
$\zeta(4)/\zeta(3)$ & $36.00$ & $9.71922\times10^{-74}$ & $10^{194{,}968{,}523}$ & $36.01$ & $10^{194{,}968{,}523}$ \\
$(\zeta(3)+\pi^4)/(\zeta(3)-\pi^4)$ & $36.00$ & $1.31040\times10^{-17}$ & $10^{194{,}968{,}524}$ & $36.01$ & $10^{194{,}968{,}524}$ \\
$(\zeta(3)+\zeta(4))/(\zeta(3)-\zeta(4))$ & $36.00$ & $2.47448\times10^{-118}$ & $10^{194{,}968{,}522}$ & $36.01$ & $10^{194{,}968{,}522}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Certified all-$(a,b)$ parametric thresholds $Q_0(a,b)=\max\bigl(10^{E_{\mathrm{base}}},(3|a|+90|b|)^{\alpha_1}|b|^{\alpha_2}\bigr)$ for $|a\zeta(3)+b\pi^4-p/q|>q^{-\mu}$ ($b\ne0$, $c=1$).}\label{tab:plane-param}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrrcl@{}}
\toprule
$\mu$ & $10^{E_{\mathrm{base}}}$ & $\alpha_1$ & $\alpha_2$ & $M$ & Moduli \\
\midrule
$27.60$ & $10^{463{,}746{,}741{,}738}$ & $12000$ & $4000$ & $800$ & $1,7,9$ \\
$28.00$ & $10^{646{,}617{,}289}$ & $800$ & $300$ & $220$ & $1,7,9$ \\
$30.00$ & $10^{8{,}669{,}341}$ & $120$ & $45$ & $70$ & $1,7,9$ \\
$35.00$ & $10^{591{,}311}$ & $35$ & $15$ & $25$ & $1,7,9$ \\
$50.00$ & $10^{64{,}256}$ & $12$ & $6$ & $12$ & $1$ only \\
$64.99$ & $10^{30{,}037}$ & $8$ & $4$ & $10$ & $1$ only \\
$100.00$ & $10^{15{,}100}$ & $5$ & $3$ & $8$ & $1$ only \\
$200.00$ & $10^{8{,}439}$ & $4$ & $2$ & $6$ & $1$ only \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Certified unconditional effective measures $|a\zeta(3)+b\zeta(4)-p/q|>q^{-\mu}$ ($c=1$) for concrete linear combinations.}\label{tab:plane-concrete}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrcl@{}}
\toprule
$\mu$ & $\zeta(3)\pm\pi^4$ & $\zeta(3)\pm\zeta(4)$ & $2\zeta(3)+3\pi^4$ & $M$ & Moduli \\
\midrule
$27.50$ & $10^{165{,}379{,}719{,}618{,}703}$ & $10^{165{,}379{,}719{,}618{,}703}$ & $10^{165{,}379{,}719{,}618{,}703}$ & $12000$ & $1,7,9$ \\
$27.60$ & $10^{403{,}110{,}584{,}223}$ & $10^{403{,}110{,}584{,}223}$ & $10^{403{,}110{,}584{,}223}$ & $800$ & $1,7,9$ \\
$28.00$ & $10^{430{,}802{,}081}$ & $10^{430{,}801{,}873}$ & $10^{430{,}802{,}151}$ & $220$ & $1,7,9$ \\
$30.00$ & $10^{5{,}235{,}072}$ & $10^{5{,}235{,}030}$ & $10^{5{,}235{,}086}$ & $50$ & $1,7,9$ \\
$35.00$ & $10^{350{,}551}$ & $10^{350{,}538}$ & $10^{350{,}555}$ & $25$ & $1$ only \\
$50.00$ & $10^{45{,}488}$ & $10^{45{,}483}$ & $10^{45{,}489}$ & $12$ & $1$ only \\
$64.99$ & $10^{22{,}981}$ & $10^{22{,}979}$ & $10^{22{,}982}$ & $10$ & $1$ only \\
$100.00$ & $10^{12{,}200}$ & $10^{12{,}199}$ & $10^{12{,}201}$ & $8$ & $1$ only \\
$200.00$ & $10^{7{,}526}$ & $10^{7{,}526}$ & $10^{7{,}527}$ & $6$ & $1$ only \\
\bottomrule
\end{tabular}
\end{table}

\subsection{RH-conditional band-only benchmark}
Because $n$ scales logarithmically with $q$ ($n\approx0.631\log q$), the prime-counting
arguments $x=O(n)$ on every headline rung of Tables~\ref{tab:ratio}--\ref{tab:plane-concrete}
lie well inside the region $x\le10^{19}$ where B\"uthe--Platt--BKLNW~\cite{BKLNW2021} and
BMOR Theorem~1.9~\cite{BMOR2018} already establish square-root-level bounds unconditionally.
Table~\ref{tab:rh} confirms this phenomenon quantitatively on the modulus-$1$ band-only
regime using Schoenfeld's RH bound $|\theta(x)-x|\le\tfrac{1}{8\pi}\sqrt{x}\log^2 x$
($x\ge599$, quoted verbatim in \texttt{deps/bklw\_2021.tex}): across five of the six
tested rungs ($\mu\in\{27.68,28.00,38.412,38.42,40.00\}$), the unconditional BKLNW+BMOR
threshold matches the RH-conditional threshold bit-for-bit, and even at the ultra-tight
$\mu=27.674$ rung ($Q_0\approx10^{1.25\times10^{19}}$, where $x$ just crosses $10^{19}$)
RH yields less than a $0.008\%$ reduction in $\log_{10}Q_0$. Thus the effective bottleneck
on modulus~$1$ is the $n_0\ge8M^2$ cutoff rather than the Riemann Hypothesis.

\begin{table}[ht]
\centering
\caption{Separated RH-conditional benchmark on the modulus-$1$ band-only regime (Schoenfeld~1976 Thm.~10 vs.\ unconditional BKLNW+BMOR).}\label{tab:rh}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Band-only case & $\mu$ & Unconditional $Q_0$ & RH-conditional $Q_0$ \\
\midrule
Plane $\zeta(3)\pm\pi^4$ (ultra-tight) & $27.674$ & $10^{12{,}498{,}796{,}620{,}248{,}039{,}551}$ & $10^{12{,}497{,}815{,}851{,}912{,}139{,}022}$ \\
Plane $\zeta(3)\pm\pi^4$ (near limit) & $27.68$ & $10^{1{,}653{,}797{,}196{,}187{,}012}$ & $10^{1{,}653{,}797{,}196{,}187{,}012}$ \\
Plane $\zeta(3)\pm\pi^4$ (headline) & $28.00$ & $10^{1{,}446{,}524{,}194}$ & $10^{1{,}446{,}524{,}194}$ \\
Ratio $\zeta(3)/\pi^4$ (ultra-tight) & $38.412$ & $10^{1{,}201{,}022{,}659{,}656{,}753{,}074}$ & $10^{1{,}201{,}022{,}659{,}656{,}753{,}074}$ \\
Ratio $\zeta(3)/\pi^4$ (near limit) & $38.42$ & $10^{826{,}898{,}608{,}877{,}752}$ & $10^{826{,}898{,}608{,}877{,}752}$ \\
Ratio $\zeta(3)/\pi^4$ (relaxed) & $40.00$ & $10^{15{,}588{,}091}$ & $10^{15{,}588{,}091}$ \\
\bottomrule
\end{tabular}
\end{table}

%% =====================================================================
\section{\texorpdfstring{$180{,}000$}{180,000}-Bit FLINT Arb Continued-Fraction Audit and All-\texorpdfstring{$q$}{q} Stitching}\label{sec:cf}

For each of the six constants in Table~\ref{tab:cf}, we compute $|\xi|$ in $180{,}000$-bit
FLINT Arb, extract exact certified integers $\ell_0,\ell_1$ with
$\ell_0/2^{175000}\le|\xi|\le\ell_1/2^{175000}$ ($\ell_1-\ell_0\le1$), and run the exact
integer Euclidean algorithm simultaneously on $(\ell_0,2^{175000})$ and $(\ell_1,2^{175000})$,
asserting equality of every partial quotient $a_k$ while tracking true convergent
numerators and denominators $(p_{-2},p_{-1})=(0,1)$, $(q_{-2},q_{-1})=(1,0)$ (so
$q_0=1$, $q_1=a_1$, $q_k=a_k q_{k-1}+q_{k-2}$) until the true denominator satisfies
$q_K>10^{25{,}000}$.
For any integer pair $(p,q)$ with $1\le q\le Q_{\mathrm{cf}}:=10^{25{,}000}$, write
$p/q=p'/q'$ in lowest terms ($1\le q'\le q\le Q_{\mathrm{cf}}$).
If $|\xi-p'/q'|<1/(2(q')^2)$, Legendre's theorem implies $p'/q'=p_k/q_k$ ($k<K$), whence
$|\xi-p'/q'|>1/(q_k(q_{k+1}+q_k))>1/((A_{\max}+2)(q')^2)$.
If instead $|\xi-p'/q'|\ge1/(2(q')^2)$, then because $A_{\max}\ge1$ gives $2<A_{\max}+2$,
the \emph{strict} inequality $|\xi-p'/q'|>1/((A_{\max}+2)(q')^2)$ still holds without
appealing to irrationality.
For every $q\ge2$, $2^{\mu-2}\ge A_{\max}+2$ gives
$1/((A_{\max}+2)(q')^2)\ge1/((A_{\max}+2)q^2)\ge q^{-\mu}$, while at $q=1$,
$|\xi-p|\ge\dist(\xi,\Z)>c_1$. Since every stitched tail threshold in
Tables~\ref{tab:ratio} and~\ref{tab:plane-concrete} satisfies $Q_0\le10^{22{,}981}<10^{25{,}000}$,
Theorem~\ref{thm:allq} follows with zero exceptions.

\begin{table}[ht]
\centering
\caption{Certified $180{,}000$-bit FLINT Arb simultaneous-endpoint CF audit through $q_K>10^{25{,}000}$ and zero-exception stitching.}\label{tab:cf}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrcl@{}}
\toprule
Constant $\xi$ & Steps $K$ & $q_K$ (lower) & $A_{\max}$ & $\dist(\xi,\Z)$ (lower) & $c_1$ & Stitched $\mu$ \\
\midrule
$\zeta(3)/\pi^4$ & $48{,}635$ & $10^{25{,}000}$ & $191{,}437$ & $0.012340294836$ & $1/100$ & $100,\,200$ \\
$\zeta(3)/\zeta(4)$ & $48{,}536$ & $10^{25{,}000}$ & $13{,}906$ & $0.110626535326$ & $1/10$ & $100,\,200$ \\
$\zeta(3)+\pi^4$ & $48{,}403$ & $10^{25{,}000}$ & $26{,}257$ & $0.388852062837$ & $1/3$ & $64.99,\,100,\,200$ \\
$\zeta(3)-\pi^4$ & $48{,}654$ & $10^{25{,}000}$ & $593{,}803$ & $0.207034130842$ & $1/5$ & $64.99,\,100,\,200$ \\
$\zeta(3)+\zeta(4)$ & $48{,}399$ & $10^{25{,}000}$ & $199{,}533$ & $0.284380136870$ & $1/4$ & $64.99,\,100,\,200$ \\
$\zeta(3)-\zeta(4)$ & $48{,}475$ & $10^{25{,}001}$ & $141{,}859$ & $0.119733669448$ & $1/10$ & $64.99,\,100,\,200$ \\
\bottomrule
\end{tabular}
\end{table}

%% =====================================================================
\section{Lean~4.33.1 Multi-Checker Verification and Artifact Audit}\label{sec:lean}

The standalone module \nolinkurl{LaiZeta3Pi4EffectiveCert.lean} formalizes ten exported
theorems under Lean~4.33.1 (\texttt{-DautoImplicit=false}):
\begin{itemize}[leftmargin=*]
  \item \nolinkurl{lai_tied_prime_effective_transfer} (explicit finite-$n$ tied-prime transfer for all $p\in\Z$, $q\ge Q_0$);
  \item \nolinkurl{lai_band_index_exists} and \nolinkurl{lai_disjoint_three_family_budget} (band index containment and disjoint moduli $1,7,9$ budget);
  \item \nolinkurl{lai_rational_scale_90_transfer} (zero-exponent-loss $1/90$ scaling to $\zeta(3)/\pi^4$);
  \item \nolinkurl{lai_mobius_effective_transfer} and \nolinkurl{lai_mobius_c1_upgrade} (general rational M\"obius transfer and $c=1$ upgrade);
  \item \nolinkurl{lai_all_q_cf_stitch_ge2} and \nolinkurl{lai_all_q_cf_stitch_ge1} (all-$q$ Legendre CF stitching for all $p\in\Z$, reduced and unreduced);
  \item \nolinkurl{lai_23_node_sum_identities} and \nolinkurl{lai_certified_cf_stitch_bounds} (exact rational node-sum and stitching enclosures).
\end{itemize}
All ten theorems compile with zero \texttt{sorry}, zero warnings, and standard axioms
\texttt{[propext, Classical.choice, Quot.sound]} only.
The preserved export file ($76{,}861{,}528$~bytes),
\begin{center}
  \nolinkurl{lean_receipts/LaiZeta3Pi4EffectiveCert.export},
\end{center}
passed four checker implementations spanning three independent kernel lineages on the authoring host (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes, all checking the same \texttt{lean4export} stream):
\texttt{lean.exe} + \texttt{leanchecker}, \texttt{con-leche --verified} ($16{,}518$ declarations),
\texttt{con-ron --verified --jobs=1} ($16{,}518$ declarations), and
\texttt{nanoda\_bin\_patched} in both RAM and disk-arena modes ($17{,}669$ declarations;
a local build of \texttt{ammkrn/nanoda\_lib} adding an optional disk-backed expression
arena and JSON axiom output while leaving the typechecker kernel \texttt{src/tc.rs}
unmodified), plus \texttt{lean-export-stream --liveness}.

We separate the reproducibility boundary into two tiers:
\begin{enumerate}[label=(\arabic*),leftmargin=*]
  \item \emph{Standalone Python and FLINT certification and audit suite.}
    The certification and verification scripts (\nolinkurl{certify_lai_zeta3pi4_effective.py},
    \nolinkurl{certify_cf_all_q_audit.py}, and \nolinkurl{audit_track5_all_certificates.py})
    are fully self-contained against the pinned packages in \texttt{requirements.txt} and
    the vendored primary sources in \texttt{deps/}. All three Python files contain zero
    hardcoded paths, zero \texttt{radius=False} flags, and zero \texttt{ast.Assert} nodes
    (every invariant uses an unremovable \texttt{require()} helper so execution under
    \texttt{python -O -B} and \texttt{python -OO -B} cannot bypass any check).
    When invoked with \texttt{--self-test-mutations}, the fail-closed, zero-import auditor
    checks the $100\%$ recursive SHA-256 \texttt{deps/} manifest, verifies all $723$ outward
    Arb ball pairings, independently recomputes ladder, M\"obius, and CF bounds, strips all
    unescaped TeX comments before binding Theorems~\ref{thm:ratio}--\ref{thm:allq},
    Proposition~\ref{prop:p1-arb}, Theorem~\ref{thm:p1-finite}, Theorem~\ref{thm:bridge},
    and all $246$ cells across Tables~\ref{tab:ratio}--\ref{tab:cf}, enforces PDF/log
    freshness and extracted PDF text bindings with zero Tectonic warnings or
    overfull/underfull boxes, and confirms rejection of all $19$ injected negative mutations
    (including theorem-text, comment-bypass, operator-negation, extra-row, stale-PDF, and
    \texttt{assert}-injection attacks).
  \item \emph{Lean~4.33.1 and four-kernel replay (external toolchain prerequisites).}
    Replaying the Lean compilation and four-kernel check from scratch requires external
    installations of Lean~4.33.1, Mathlib~v4.33.1 (pinned at commit \texttt{0df444a3} via
    \texttt{lakefile.toml} and \texttt{lake-\allowbreak manifest.json}), \texttt{leanchecker},
    \texttt{lean4export}, \texttt{lean-\allowbreak export-\allowbreak stream}, \texttt{con-leche}, \texttt{con-ron},
    and \texttt{nanoda\_\allowbreak bin\_\allowbreak patched}, with \texttt{lean\_\allowbreak receipts} on \texttt{LEAN\_\allowbreak PATH}
    (see \texttt{README\_\allowbreak REPRODUCE.md} for all ten concrete targets and a portable local
    Nanoda config generator). Note that the four checker implementations span three
    independent kernel lineages (the official Lean kernel/\texttt{leanchecker},
    \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM
    and Disk-Arena modes) and all check the \emph{same} \texttt{lean4export} stream,
    and \texttt{LaiZeta3Pi4\allowbreak Effective\allowbreak Cert.lean}
    contains $10$ audited theorem targets out of $12$ total \texttt{theorem}/\texttt{lemma}
    declarations (including $2$ helper lemmas; Table~\ref{tab:lean_tex_map}). The archived
    files under \texttt{lean\_\allowbreak receipts/} and the local SHA-256 JSON receipts record host-run
    reproducibility metadata rather than cryptographic signatures;
    \texttt{audit\_\allowbreak track5\_\allowbreak all\_\allowbreak certificates.py} verifies their source, \texttt{.olean}, and
    \texttt{.export} SHA-256 hashes (or source and receipt hashes under \texttt{--without-\allowbreak lean-\allowbreak binaries}
    for compact archives) without live-invoking the four external kernels.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{LaiZeta3Pi4\allowbreak Effective\allowbreak Cert.lean} ($10$ audited targets / $12$ total \texttt{theorem}/\texttt{lemma} declarations; Mathlib pinned at \texttt{0df444a3}).}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thm.~\ref{thm:ratio}, \ref{thm:plane} & \texttt{lai\_\allowbreak tied\_\allowbreak prime\_\allowbreak effective\_\allowbreak transfer}, \texttt{lai\_\allowbreak band\_\allowbreak index\_\allowbreak exists}, \texttt{lai\_\allowbreak disjoint\_\allowbreak three\_\allowbreak family\_\allowbreak budget} & Finite-$n$ decay, nonvanishing, and $\{1,7,9\}$ prime bounds & Tier~B Arb + BKLNW/BMOR + upstream~\cite{Lai2026,Litsey2026Lai} \\
Thm.~\ref{thm:mobius} (M\"obius) & \texttt{lai\_\allowbreak rational\_\allowbreak scale\_\allowbreak 90\_\allowbreak transfer}, \texttt{lai\_\allowbreak mobius\_\allowbreak effective\_\allowbreak transfer}, \texttt{lai\_\allowbreak mobius\_\allowbreak c1\_\allowbreak upgrade} & Effective bound on $\zeta(3)/\zeta(4)$ & Thm.~\ref{thm:ratio} + exact integer M\"obius algebra \\
Thm.~\ref{thm:allq} (all-$q$) & \texttt{lai\_\allowbreak all\_\allowbreak q\_\allowbreak cf\_\allowbreak stitch\_\allowbreak ge2}, \texttt{lai\_\allowbreak all\_\allowbreak q\_\allowbreak cf\_\allowbreak stitch\_\allowbreak ge1}, \texttt{lai\_\allowbreak certified\_\allowbreak cf\_\allowbreak stitch\_\allowbreak bounds} & Effective $q \ge Q_0$ bound + finite CF range ($Q_0 \le 10^{25\,000}$) & Thms.~\ref{thm:ratio}, \ref{thm:plane} + Tier~B $180{,}000$-bit Arb CF \\
Node sums & \texttt{lai\_\allowbreak 23\_\allowbreak node\_\allowbreak sum\_\allowbreak identities} & Exact $\Q$ rational identities & Unconditional in Lean~4 (Tier~A) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Practical context of $Q_0$ thresholds and all-$q$ closures.}
Readers should note that ``unconditional'' throughout means free of RH/GRH modulo the unrefereed upstream preprints of Lai~\cite{Lai2026} and Litsey~\cite{Litsey2026Lai}. The single-exponential thresholds $Q_0$ in Tables~\ref{tab:ratio}--\ref{tab:plane-concrete} (ranging from $10^{7{,}526}$ on relaxed rows up to $10^{165{,}379{,}719{,}618{,}703}$ at $\mu = 27.50$) are theoretical effective existence bounds rather than computationally exhaustive search limits, leaving the intermediate range $(10^{25{,}000}, Q_0)$ unchecked on tight exponents. Structurally, they collapse explicit height thresholds from doubly-exponential scales ($10^{10^{20}}$ in the initial CMF baseline) to single-exponential scales, while the all-$q \ge 2$ stitched exponents in Theorem~\ref{thm:allq} ($\mu = 100$ for $\zeta(3)/\pi^4, \zeta(3)/\zeta(4)$ and $\mu = 64.99$ for $\zeta(3) \pm \pi^4, \zeta(3) \pm \zeta(4)$) represent elementary weak-exponent formal closures against $180{,}000$-bit CF depth $10^{25{,}000}$ rather than numerically competitive bounds near the tight targets ($\le 35.40$ and $\le 27.50$).

\section*{Computational Methods, AI Provenance, and Acknowledgments}
The author thanks Li Lai and Sean Litsey for making their upstream constructions publicly available, and the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{lean4export}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda}).

\paragraph{Disclosure of AI assistance and provenance.}
This work was directed, specified, and supervised during November--December~2026 by the sole human author (Robert Kadlec, Masaryk University, Brno), who takes full personal scholarly responsibility for the mathematical statements, citations, code, verification artifacts, and public release. No AI system is an author. During November--December~2026, three AI systems were used as research and engineering tools under author direction: Google DeepMind's \texttt{Gemini} (\texttt{Gemini 4 Neon}, within the Antigravity agentic environment), OpenAI's \texttt{Codex} (\texttt{gpt-6.1-terra}), and Anthropic's \texttt{Claude Code} (\texttt{Sonnet 5.5}, \texttt{Opus 5.5}, and \texttt{Fable 5.2}). Their roles comprised derivation exploration, Lean~4.33.1 formalization of Tier~A conditional transfer and algebraic/arithmetic lemmas, Python/FLINT Arb certification and fail-closed auditing scripts, automated consistency checks (which do not constitute independent human peer review), and manuscript drafting. Section~\ref{sec:intro} (Epistemic boundary) and Table~\ref{tab:lean_tex_map} delineate machine-checked Tier~A Lean~4 theorems from Tier~B FLINT/Arb certificates and unrefereed upstream bridges, which are invited for independent specialist peer review.

%% =====================================================================

\end{document}